\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{1dec1f21c0b5d3085de80089a41ff15a048b2613d1da3f8fe1614a3520d79001}

\newcommand{\N}{\mathbb N}
\newcommand{\PHP}{\mathrm{PHP}}
\newcommand{\res}{\mathrm{res}}
\newcommand{\tru}{\mathsf{t}}
\newcommand{\fal}{\mathsf{f}}

\title{Cook's theorem on extended-resolution refutations of the pigeonhole formulas}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Cook's theorem on extended resolution for the pigeonhole formulas}

\hypersetup{
  pdftitle={Cook's theorem on extended-resolution refutations of the pigeonhole formulas},
  pdfauthor={Yifeng Li},
  pdfsubject={For every n, the pigeonhole formula PHP(n+1,n), which says that n+1 pigeons sit in n holes with at most one pigeon per hole, has an extended-resolution refutation with at most 2(n+1)\textasciicircum 3 extension variables, each defined as the conjunction of two literals, and at most 7(n+1)\textasciicircum 4 lines. With it we state, in the same encoding, the soundness of resolution and of the extension rule and the unsatisfiability of PHP(n+1,n). All statements are proved in Lean 4.},
  pdfkeywords={proof complexity, resolution, extended resolution, pigeonhole principle, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
For every $n$, the pigeonhole formula $\PHP(n+1,n)$, which says that $n+1$ pigeons sit in $n$ holes
with at most one pigeon per hole, has an extended-resolution refutation with at most $2(n+1)^3$
extension variables, each defined as the conjunction of two literals, and at most $7(n+1)^4$ lines.
With it we state, in the same encoding, the soundness of resolution and of the extension rule and
the unsatisfiability of $\PHP(n+1,n)$. All statements are proved in Lean~4.
\end{abstract}


This note registers the theorems of batch \texttt{B0002} of \cite{clarelab2026math}. Their main
statement is Cook's theorem on short refutations of the pigeonhole formulas in extended resolution.
Each theorem below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

\emph{Formulas.} Variables are natural numbers. A literal is a pair $(x,b)$ of a variable $x$ and a
truth value $b\in\{\tru,\fal\}$; we write $x$ for $(x,\tru)$ and $\neg x$ for $(x,\fal)$, and
$\bar\ell$ for the literal with the same variable as $\ell$ and the other truth value. A clause is a
finite list of literals and a formula is a finite list of clauses. An assignment
$a\colon\N\to\{\tru,\fal\}$ satisfies $(x,b)$ if $a(x)=b$, a clause if it satisfies one of its
literals, and a formula if it satisfies each of its clauses; a formula is satisfiable if some
assignment satisfies it. A variable occurs in a formula if it is the variable of a literal of one of
its clauses.

\emph{Resolution.} For clauses $C,D$ and a variable $x$ with $x\in C$ and $\neg x\in D$, the
resolvent $\res_x(C,D)$ is the list $C$ with every occurrence of $x$ removed, followed by the list $D$
with every occurrence of $\neg x$ removed. A clause is derivable from a formula $\varphi$ if it lies
in the smallest set of clauses that contains the clauses of $\varphi$ and contains $\res_x(C,D)$
whenever it contains $C$ and $D$ with $x\in C$ and $\neg x\in D$. A derivation from $\varphi$ is a
list of clauses $C_1,\dots,C_L$ in which every $C_k$ is a clause of $\varphi$ or equals
$\res_x(C_i,C_j)$ for some $i,j<k$ and some variable $x$ with $x\in C_i$ and $\neg x\in C_j$; its
length is $L$.

\emph{Extension.} For a variable $z$ and literals $\ell,\ell'$ let $D(z,\ell,\ell')$ be the three
clauses $\neg z\lor\ell$, $\neg z\lor\ell'$ and $\bar\ell\lor\bar\ell'\lor z$, which say that $z$ is
equivalent to $\ell\land\ell'$. An extension sequence $(z_k,\ell_k,\ell'_k)_{1\le k\le m}$ for a
formula $\varphi$ has the formulas $\varphi_0=\varphi$ and $\varphi_k=\varphi_{k-1}$ followed by
$D(z_k,\ell_k,\ell'_k)$, and its result is $\varphi_m$. It is fresh if for every $k$ the variable
$z_k$ does not occur in $\varphi_{k-1}$ and differs from the variables of $\ell_k$ and $\ell'_k$.

\emph{Pigeonhole formulas.} For $n\in\N$, $i\le n$ and $j<n$ let $p_{i,j}$ be the variable $in+j$.
The formula $\PHP(n+1,n)$ consists of the clauses $p_{i,0}\lor\dots\lor p_{i,n-1}$ for $i\le n$ and
$\neg p_{i,j}\lor\neg p_{i',j}$ for $i<i'\le n$ and $j<n$.

\begin{theorem}[Cook's theorem]\label{thm:cook}
For every $n\in\N$ there are an extension sequence $(z_k,\ell_k,\ell'_k)_{1\le k\le m}$ for
$\PHP(n+1,n)$ with $m\le2(n+1)^3$ and a derivation of length at most $7(n+1)^4$ from its result in
which the empty clause occurs, such that for every $k$ the variable $z_k$ does not occur in
$\PHP(n+1,n)$, differs from $z_j$ and from the variables of $\ell_j$ and $\ell'_j$ for every $j<k$,
and differs from the variables of $\ell_k$ and $\ell'_k$.
\end{theorem}

\begin{theorem}[Soundness of resolution and of extension]\label{thm:sound}
Let $\varphi$ be a formula.
\begin{enumerate}
\item If the empty clause is derivable from $\varphi$, or occurs in a derivation from $\varphi$, then
  $\varphi$ is unsatisfiable.
\item Let $z$ be a variable that does not occur in $\varphi$ and $\ell,\ell'$ literals whose
  variables differ from $z$, and let $\psi$ be $\varphi$ followed by $D(z,\ell,\ell')$. Then $\psi$
  is satisfiable if and only if $\varphi$ is, and if the empty clause is derivable from $\psi$, then
  $\varphi$ is unsatisfiable.
\item Let $\psi$ be the result of a fresh extension sequence for $\varphi$. Then $\psi$ is
  satisfiable if and only if $\varphi$ is, and if the empty clause occurs in a derivation from
  $\psi$, then $\varphi$ is unsatisfiable.
\item For every $n\in\N$ the formula $\PHP(n+1,n)$ is unsatisfiable.
\end{enumerate}
\end{theorem}

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:cook}.} Cook \cite{Cook76} gives a short proof of the pigeonhole principle using
extended resolution. New is the Lean proof, for the encoding of \cref{sec:statements}, with
extension variables defined by conjunctions of two literals and with the bounds $2(n+1)^3$ and
$7(n+1)^4$ for every $n$.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0002} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0002}{\texttt{\rev}}. The file
\path{batches/B0002/B0002/Statements/Resolution.lean} defines formulas, satisfiability
(\texttt{B0002.Statements.Sat}), resolvents (\texttt{resolve}), derivability
(\texttt{Derivable}), the clauses $D(z,\ell,\ell')$ (\texttt{tseitin}) and extension
(\texttt{extend}, \texttt{extendAll}), and the statements \texttt{ResolutionSound},
\texttt{ExtendEquisat} and \texttt{ExtendRefutes}. The file
\path{batches/B0002/B0002/Statements/Cook.lean} defines derivations (\texttt{DagDeriv}), the
formula $\PHP(n+1,n)$ (\texttt{php}), the freshness conditions (\texttt{chainFresh},
\texttt{freshList}) and the statements \texttt{CookPHP}, \texttt{DagSound}, \texttt{PhpUnsat},
\texttt{ExtendAllEquisat} and \texttt{ExtendAllRefutes}, all in the namespace
\texttt{B0002.Statements}. The file \path{batches/B0002/B0002/Verify.lean} proves them as the
theorems \texttt{B0002.R0008} (\cref{thm:cook}), \texttt{B0002.ResolutionSound\_holds},
\texttt{B0002.DagSound\_holds}, \texttt{B0002.ExtendEquisat\_holds},
\texttt{B0002.ExtendRefutes\_holds}, \texttt{B0002.ExtendAllEquisat\_holds},
\texttt{B0002.ExtendAllRefutes\_holds} and \texttt{B0002.PhpUnsat\_holds} (\cref{thm:sound}) and
prints their axioms. The batch is built with Lean~4 version~4.33.1 and Mathlib at commit
\texttt{0df444a360eaa60ab8c11dca51a86af692955474}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}